\documentclass[10pt]{article}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newenvironment{proof}[1][Proof]{\par\noindent\textit{#1.}\ }{\hfill\(\square\)\par\medskip}
\makeatletter
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep{\bfseries #1 #2.}]\normalfont}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep{\bfseries #1 #2 (#3).}]\normalfont}
\makeatother
\newcommand{\rev}{\operatorname{rev}}

\hypersetup{pdfauthor={Xiuzhi Yang}}

\title{A Nine-Dimensional Counterexample to Slater's Noncyclic 1-Skew Gray Code Conjecture and Higher-Dimensional Constructions}
\author{Xiuzhi Yang}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We refute Slater's noncyclic binary \(1\)-skew Gray code conjecture, in the form that no complete code exists in any dimension \(n>7\). We give a Hamilton path in the nine-dimensional binary cube whose successive flip indices always differ by one. The complete 511-flip certificate is specified by nine short words printed in the paper, and its coverage reduces to exact partitions of the seven-dimensional cube. Separately, we give explicit ten-dimensional path and cycle lower bounds of 996 and 988 vertices, determine the seven-dimensional optima, and prove a common asymptotic lower bound of \(35515/36864\) for optimal path and cycle coverage by iterating local insertions. We prove restrictions on several explicit matching and interface families. The counterexample is noncyclic; neither these restrictions nor the density result settle the existence of complete higher-dimensional cycles.
\end{abstract}

\section{Statement of the conjecture}
Write \(Q_n=\{0,1\}^n\), with adjacency defined by one-bit flips and coordinates numbered \(1,\ldots,n\). Direction \(d\) toggles bit \(2^{d-1}\) in the integer encoding. In a \(1\)-skew path the vertices are distinct and consecutive flip indices satisfy \(|d_{i+1}-d_i|=1\). In a cycle the same rule applies at both turns across the closing edge. There is no coordinate wraparound. Write \(L_n,C_n\) for the respective maximum vertex counts, with \(C_n=0\) when no cycle exists. A code is complete if it visits all \(2^n\) vertices.

In the formulation discussed by Himelfarb and Schwartz~\cite[Sec.~II]{hir}, the noncyclic conjecture asserts that \(L_n<2^n\) for every \(n>7\). Brenner et al.~\cite[Sec.~6]{venn} also record the Hamilton-path question, with historical references to Slater~\cite{slater}. We test this exact quantifier and adjacent-coordinate rule, not the distinct cyclic question or the weaker requirement that merely most turns be legal. The following \(n=9\) witness is sufficient by itself.

\begin{theorem}[Counterexample in dimension nine]\label{thm:counterexample}
There is a complete noncyclic binary \(1\)-skew Gray code in \(Q_9\), starting at \(0\) and ending at \(e_3+e_5+e_7\). Consequently \(L_9=512\), and the noncyclic nonexistence conjecture is false.
\end{theorem}
\section{Explicit certificate}
Write a vertex as \((x_1,u,x_9)\), where \(u\in\{0,\ldots,127\}\) encodes coordinates 2 through 8, with coordinate 2 least significant. A direction \(d\in\{2,\ldots,8\}\) updates \(u\) by XOR with \(2^{d-2}\). Directions 1 and 9 change only the corresponding outer bit.

The nine words are:
\begin{samepage}\begin{verbatim}
A  432345654567654565434567656787656765456787678
B  876787654567656787656765434565456765456543234565432
C  23456765432
D  234565434567656787656765456787678
E  234565456787678
F  8767876543456787678
G  87678765456765678765676543456543234565456765456543234565432
H  23456543234565456765456543234565456787678
I  2345654323456545676545654323456543456765678765676
\end{verbatim}\end{samepage}
Use a superscript \(R\) to denote reversal of a word, and concatenate the following transitions, starting at the zero vertex:
\[
\begin{split}
W={}&A\,9\,B\,1\,B^R\,9\,B\,1\,C\,1\,D\,9\,D^R\,1\\[-2pt]
 &{}\quad E\,9\,F\,9\,G\,1\,H\,9\,H^R\,1\,I .
\end{split}
\]
For each inner word \(J\), let \(S_J\) be the set obtained by recording its stated starting state and the state after each of its flips. The endpoints, sizes and exact bit masks \(M_J=\sum_{u\in S_J}2^u\) are as follows.
\begin{center}
\small
\begin{tabular}{@{}crrrl@{}}
\toprule
Word & Start & End & Size & Hexadecimal mask \\ \midrule
A&0&79&46&\texttt{8808888888088808aa2aaaaaaa2aaafb}\\
B&79&23&52&\texttt{8808888888088808aa2aaaaaabfbabfb}\\
C&23&55&12&\texttt{000000000000000001d1010001d10100}\\
D&55&78&34&\texttt{440444444404440445d5455544044404}\\
E&55&12&16&\texttt{100010001000100011d1111110001000}\\
F&12&14&20&\texttt{50005000500050005000505550005000}\\
G&14&71&60&\texttt{67f7677767f767f74404444444044404}\\
H&71&76&42&\texttt{33f3333333f333f31000100010001000}\\
I&71&42&50&\texttt{27f7277727f727f70404040004040404}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Within each of the nine words, successive digits differ by one. The stated endpoints match across the concatenation because each inserted outer flip keeps \(u\) unchanged. Every join across a direction 1 uses the triple \(2,1,2\); every join across a direction 9 uses \(8,9,8\). These checks also apply to the reversed words.

Each mask can be obtained by starting with \(2^u\) at the listed start and OR-ing into it the bit \(2^u\) after each update. Its population count is the number of flips plus one, so no word repeats an inner vertex. The masks give three disjoint partitions of \(U=\{0,\ldots,127\}\):
\[
 S_A\sqcup S_C\sqcup S_F\sqcup S_I =
 S_B\sqcup S_D\sqcup S_H =
 S_B\sqcup S_E\sqcup S_G = U .
\]
For each group, the masks have pairwise zero AND and OR equal to \(2^{128}-1\). Tracking \((x_1,x_9)\) along \(W\), fibers \((0,0)\) and \((0,1)\) use the first and third partitions respectively, and fibers \((1,0)\) and \((1,1)\) each use the second. Reversal does not change an inner vertex set. All \(4\cdot128=512\) vertices are therefore visited exactly once. The final outer bits are both zero and the last inner state is \(42\), giving the integer vertex \(2\cdot42=84=2^2+2^4+2^6\) with coordinate 1 as the least significant bit.
\end{proof}

\paragraph{Independent replay.}
The annex contains the expanded word, the nine block words and a standalone verifier. Checking all 511 flips and all 510 consecutive pairs requires only integer arithmetic. The endpoints have Hamming distance three, so this particular certificate is not a cycle.
\section{Historical context and relation to prior work}\label{sec:history}
\paragraph{From restricted transitions to the path graph.}
Slater's 1979 problem-session note and 1989 research problems are the historical sources cited by later authors~\cite{slater79,slater,hir,venn}. Bultena and Ruskey~\cite{br} formalized transition restrictions using a graph on the coordinate directions: a full Gray path is allowed when its successive-direction pairs are edges of that graph. They distinguish Hamilton paths from cyclic codes. In this language the present condition uses the ordinary path graph on the coordinates, not a cycle graph. Wilmer and Ernst~\cite{we} studied which transition graphs can arise, including constructions in narrower classes. M\"utze's survey~\cite{survey} places these restrictions in the broader Gray-code literature.

\paragraph{Many legal vertices versus many legal turns.}
Wilson and Blaum~\cite{wb} constructed adjacent-transition codes recursively, including a seven-bit cyclic example with 104 vertices. Himelfarb and Schwartz~\cite{hir} later obtained binary families of positive asymptotic coverage using recursive constructions; their Construction E is the baseline for the four-fiber induction below. In another direction, Brenner et al.~\cite[Sec.~6]{venn} construct Hamilton paths having asymptotically almost all turns legal. That conclusion concerns the fraction of legal turns on a path that visits every vertex; it is distinct from large coverage by a path whose every turn is legal. Neither type of approximation alone implies a complete 1-skew path.

\paragraph{What the present results change.}
The witness in Theorem~\ref{thm:counterexample} simultaneously attains complete coverage and legality of every turn in dimension nine. Thus it refutes the universal nonexistence statement in the noncyclic setting. It does not require an asymptotic argument. Separately, the construction below raises the proved coverage lower bound in large dimensions and the exclusions quantify precisely which specific matching and interface families cannot close. We use the later sources for the exact modern formulation and do not infer a cyclic refutation.

\section{Asymptotic coverage bounds}
\begin{theorem}[All-dimensional lower bounds]\label{thm:counts}
Put \(c=35515/36864\). The following bounds hold in the indicated ranges:
\[
\begin{array}{lll}
L_n\ge c2^n-\frac43n+\frac{100}9,& n\ge17,&n\equiv1\pmod2;\\
L_n\ge c2^n-\frac83n+\frac{224}9,& n\ge18,&n\equiv0\pmod2;\\
C_n\ge c2^n-\frac{16}3n+\frac{496}9,& n\ge19,&n\equiv1\pmod2;\\
C_n\ge c2^n-\frac23n-\frac{1000}9,& n\ge20,&n\equiv0\pmod2.
\end{array}
\]
In particular both \(\liminf_n L_n/2^n\) and \(\liminf_n C_n/2^n\) are at least \(c\).
\end{theorem}

\section{The four-fiber lift and insertion invariant}
Let \(\ell\ge3\) and \(m=2\ell+3\). An admissible seed \(A=(a_0,\ldots,a_{s-1})\) is a legal path in \(Q_m\), starting at 0, with first and last directions \(m\) and 1. Its first \(\ell+3\) flips are \(m,m-1,\ldots,\ell+1\). Set
\[
h_j=\sum_{i=m-j}^{m-1}2^i,\qquad
h=h_{\ell+2},\qquad
f_j=h+\sum_{i=\ell-j}^{\ell-1}2^i\quad (1\le j\le\ell).
\]
The seed must avoid all \(f_j\). Put \(r=\ell-3\), define \(\phi_j(u)=h_j+2^{\ell-1}u\) for \(0\le j\le r\), and set
\[
H=\{0,32,48,56,64,96,112,120\},\qquad
H_*=\{0,64,96,112,120\}.
\]
The \(\phi_j\) embed seven-dimensional faces with disjoint fixed higher-bit patterns. We impose two additional conditions: \(\phi_j(8),\phi_j(40),\phi_j(104),\phi_j(72)\) occur consecutively in that order or its reverse; and the occupied subset of \(\phi_j(H)\), pulled back to \(H\), is \(\{0\}\) for \(j<r\) and \(H_*\) for \(j=r\).

\begin{lemma}[Local insertion]
If the indicated four-point fragment occurs in an otherwise arbitrary legal path and the eight vertices of \(H\) are unoccupied in that face, one may add those eight vertices while preserving both external edges and legality.
\end{lemma}
\begin{proof}
In local coordinates replace \((8,40,104,72)\) by
\[
(8,40,56,48,32,0,64,96,112,120,104,72).
\]
The new direction word is \((6,5,4,5,6,7,6,5,4,5,6)\), with the same first and last directions as \((6,7,6)\). The vertex list introduces exactly \(H\); reversal gives the other orientation. The seven active bits of the face are consecutive, so their global direction indices differ from the local ones by a common shift.
\end{proof}

\begin{lemma}[Inductive lift]\label{lem:lift}
There is a legal cycle of size \(4s\) in \(Q_{m+2}\), and an admissible seed \(A^+\) there with parameter \(\ell+1\), the same occupation invariant, and size \(4s+8(\ell-3)\).
\end{lemma}
\begin{proof}
The following is Construction E of \cite{hir} in integer coordinates, followed by the insertion. Put \(b=2^{m+1}\), \(A_*=(a_1,\ldots,a_{s-1})\), and concatenate the lists
\[
B=(0,\ 2A+b,\ 2\rev(A)+1+b,\ 2A+1,\ 2\rev(A_*)).
\]
The four choices of newly added low and high bit separate the copies. In the low-bit seams the turns come from \((2,1,2)\), and in the main high-bit seam from \((m+1,m+2,m+1)\). The final vertex \(2a_1\) closes to 0 in direction \(m+1\); its incoming direction is \(m\) and the outgoing direction at 0 is \(m+2\). This gives a legal cycle of size \(4s\).

Remove the last \(\ell+1\) vertices \(2a_{\ell+1},\ldots,2a_1\) and append \(2f_1,\ldots,2f_\ell,2f_\ell+1\). The retained endpoint is \(2h\), entered in direction \(\ell+2\), and the new tail uses \(\ell+1,\ldots,1\). The projected tail lies in the old forbidden set, so is disjoint from the copied vertices. It preserves the size. The new forbidden set is \(b+2f_j\) for \(1\le j\le\ell\), together with \(b+2f_\ell+1\). This set is disjoint from the copied vertices by projection and from the new tail by the new high bit. The required descent is inherited at the start of the first copy.

For \(1\le j\le r\), use the new face \(\psi_j(u)=2h_j+2^\ell u\) in the fourth copy. For \(j<r\) its only previously occupied member of \(H\) was the projected prefix vertex \(a_j\), now removed. For \(j=r\), the occupied values in \(H_*\) correspond to \(a_r,\ldots,a_{r+4}\), all removed since \(r+4=\ell+1\). The sole possible entry of the replacement tail into any of these faces is \(2f_1\) in the terminal face at local value 125, outside \(H\); the other tail points violate fixed-bit conditions. The four flank vertices survive because they are not on the deleted prefix. Thus each of these pairwise disjoint faces accepts the eight-vertex insertion. They have new high bit 0; the forbidden set and the initial descending segment away from 0 have high bit 1. Nothing changes at the external endpoints.

For the new invariant faces with index at least 1, the high bit is 1 and projection identifies them with the old invariant faces, in order. They lie in the first whole copy, so the fragment order and exact occupancies persist. The new face with index 0 instead comes from the old index-0 face in the fourth copy with 0 restored. If \(r>0\), it still has just 0 from \(H\). If \(r=0\), the extra four values in \(H_*\) are removed with the prefix. In this case the tail avoids \(H\) as well: at \(2f_1\) the local value is 125, and the other final vertices do not lie in the face. No insertion takes place in the new zero face, because every \(\psi_j\) used above has nonzero fixed high bits. This proves the exact occupancy and consecutive-fragment condition at all next-level faces, including the boundary case \(\ell=3\).
\end{proof}

\section{Counts and a closing operation for even dimensions}
Fix initial parameters \(m=2\ell_0+3\) and \(s=s_0\). With \(s_k=|A_k|\) after \(k\) applications of Lemma~\ref{lem:lift}, let \(q=8(3\ell_0-8)/9\). The recurrence and its solution are
\[
s_k=4s_{k-1}+8(k+\ell_0-4),\qquad
s_k=(s+q)4^k-\tfrac83 k-q .
\]
The seed itself provides an odd-dimensional path. Doubling it in reverse and forward order across the next highest direction provides an even-dimensional path of size \(2s_k\), with seam through the old highest direction. The unmodified four-fiber cycle from \(A_{k-1}\) has size \(4s_{k-1}\) in dimension \(m+2k\).

For even-dimensional cycles we use a finite connector. Assume that in \(Q_m\) there is a legal path \(P_0\) contained in the seed's vertex set, with the same endpoints and first and last directions, and with \(|P_0|=s-\delta\). Let \(T\) be a simple legal connector of \(t\) edges, starting at \(f_{\ell_0}\), with first and last directions 1 and \(m\). It avoids \(P_0\), ends at a vertex \(z\) outside the seed and forbidden set, and every vertex of \(T\) is nonzero modulo \(2^{\ell_0-1}\).

\begin{proposition}[Even-dimensional closing]\label{prop:closing}
Under these finite hypotheses, for every \(k\ge1\) there is a legal cycle in dimension \(m+2k+1\) with \(2(s_k-\delta+t+2k-1)\) vertices.
\end{proposition}
\begin{proof}
Project any lifted vertex back to its \(m\) initial bits by \(\pi_k(v)=\lfloor v/2^k\rfloor\bmod 2^m\). One lift sends \(v\) to values of the form \(2v+u+2^{m+2k+1}w\) for new bits \(u,w\), preserving this projection. Each inserted vertex at level \(k\) is divisible by \(2^{\ell_0+k-1}\), hence projects to a multiple of \(2^{\ell_0-1}\). Ordinary new tail points project to the initial forbidden set. Other points project into the seed. Thus every lifted copy of \(z\) is vacant, and insertions cannot meet any fixed projection vertex of \(T\).

For \(k\ge1\) define \(\eta_k=\sum_{i=m+k}^{m+2k-2}2^i\) and
\[
{\cal R}_k=\{u+2^k x+\eta_k : 0\le u<2^k,\ u\equiv1\pmod2,\ 0\le x<2^m\}.
\]
In this region the outermost low and high added bits are respectively 1 and 0, and the internal added high bits are 1. The outer bits select the third full copy; the inner high bits successively allow only the first or second full copy, not the truncated fourth copy or the inner tail. Accordingly the occupied vertices are precisely the copies of \(A_0\) in these fibers and the last vertex \(e_k=(2^k-1)+2^kf_{\ell_0}+\eta_k\). The current insertions have outer low bit 0, and any earlier insertion (including its replaced edge) has one of the specified inner high bits 0. Thus this region and its seed copies are unchanged by insertions. In particular \(x\mapsto1+2^kx+\eta_k\) is a consecutive forward copy of \(A_0\) (third outer copy, first inner copies). Replace it by the corresponding image of \(P_0\), which keeps the external interfaces.

Starting at \(e_k\), add flips \((2,\ldots,k)\), then the directions of \(T\) shifted up by \(k\), then \((m+k+1,\ldots,m+2k)\). The first segment has constant projection \(f_{\ell_0}\) and lies in \({\cal R}_k\), where it meets no previous vertex except \(e_k\). The second lies in the selected copy's fiber and avoids \(P_0\). The last has the permanently vacant original projection \(z\). Since \(T\) is simple, the three segments meet each other only at the two required junctions. The first segment is empty for \(k=1\); in either case the turns at the junctions are legal by the endpoint directions of \(T\). This adds \(t+2k-1\) vertices and leaves a legal path with first and last directions both \(m+2k\). Take a reverse copy in the other layer of the next highest coordinate and join the two matching endpoints there. Both seams use the new highest direction next to the old highest direction, so this closes the stated cycle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counts}]
The finite seed data specified in Section~\ref{sec:replay} give \((m,\ell_0,s)=(17,7,126264)\) and \((\delta,t,z)=(76,27,1044)\); the connector avoids residue 0 modulo 64. Direct replay checks the full seed and the connector conditions. Hence \(q=104/9\) and \((s+q)/2^m=35515/36864\). Use \(s_k\) for odd paths, \(2s_k\) for even paths, \(4s_{k-1}\) for odd cycles, and Proposition~\ref{prop:closing} for even cycles. Substitution gives the displayed bounds. The linear error terms divided by \(2^n\) vanish.
\end{proof}

\section{Why this fixed-seed construction cannot be complete}
\begin{proposition}\label{prop:limit}
For every fixed admissible seed with the occupation invariant, the normalized seed counts converge to
\[
c_{\rm seed}=(s+q)/2^m\le1-\frac{48\ell_0-98}{9\,2^m}<1 .
\]
None of the path or cycle outputs above, including those from an arbitrary admissible finite connector, is complete in any of its applicable dimensions.
\end{proposition}
\begin{proof}
Write \(d_0=2^m-s\). The \(\ell_0-3\) nonterminal faces give seven vacancies each and the terminal face gives three. The forbidden set contributes \(\ell_0\) other vacancies: its first point has terminal-face local value 125 and its other points fail the fixed low-bit condition. Thus \(d_0\ge8\ell_0-18\), so \(d_0-q\ge(48\ell_0-98)/9>0\). The formula for \(s_k\) gives the limit and positive deficits \(d_k=(d_0-q)4^k+\tfrac83k+q\) at every level. The odd cycles and doubled even paths inherit positive deficits. For the connector, its \(t+1\) vertices are disjoint from \(P_0\), so \(t+1\le d_0+\delta\). The pre-closing path has deficit
\[
d_k+\delta-t-2k+1\ge(d_0-q)(4^k-1)+\tfrac23 k+2>0 .
\]
The closing operation doubles that deficit.
\end{proof}
This is not a universal density upper bound. It does not rule out changing the seed along a sequence of dimensions or using another lift. More generally, if a fourfold lift makes \(g_k\) genuine additions at step \(k\), then \(d_k/4^k=d_0-\sum_{j=1}^k g_j/4^j\). Convergence to full density requires exhausting this exact budget. Even convergence to full density would not imply existence of complete codes in infinitely many dimensions.

\section{Explicit matching obstructions}
Fix an even-direction perfect matching \(M\) of a cube. Its odd compatibility graph contains an odd-direction edge precisely when its direction is adjacent to both even matching directions at the ends. It has degree at most two. An odd matching taken from this graph, together with \(M\), defines a full legal cycle exactly when their union is a single cycle; for a full legal path the odd matching leaves exactly two vertices uncovered and the union must be connected. The path statement only concerns even end directions. Write \(\kappa(M)\) for the smallest number of components in the union of \(M\) and a compatible perfect odd matching, or \(+\infty\) if there is none.

\begin{theorem}[One-coordinate square switches]\label{thm:switch}
Let \(m\ge3\) be odd. Assume the direction-\((m-1)\) edges of \(M\) are invariant under translation in direction \(m\), and \(\kappa(M)\ge3\). Copy \(M\) into the two layers of a new direction \(m+1\); independently, replace the two copies of any direction-\((m-1)\) edge by the other two sides of its square. No matching in this family extends to a complete legal path or cycle.
\end{theorem}
\begin{proof}
The translating pairs of eligible old edges give disjoint three-dimensional blocks in directions \(m-1,m,m+1\). In a block with one square switched, the switched vertices have no compatible odd direction except \(m\). If no endpoint is in the block, the mandatory direction-\(m\) edges complete a closed eight-cycle using the even matching. If both squares are switched, two disjoint four-cycles are forced except where an odd edge is omitted. Each omitted edge uses up two path endpoints; both four-cycles cannot be opened. Cycles therefore allow no switches, and with no switches the layers are disconnected.

For a path, at most two single switches can occur, each requiring an endpoint in its block. The compatible odd edges cannot cross the new even coordinate, so each layer has an even number of unmatched vertices. Both endpoints lie in one layer, leaving a perfect odd matching in the other. Restore the at most two switched old-direction edges in that latter layer. Its odd matching is compatible with the restored \(M\), since the direction set for a switched vertex was narrowed to \(m\); hence the restored union has at least three components, or was impossible if \(\kappa(M)=+\infty\). Removing again at most two restored edges leaves at least one closed component completely untouched. It has no edges crossing the new direction, which contradicts connectedness.
\end{proof}

\paragraph{Finite consequences.}
For the specified nine-dimensional matching extracted from the counterexample, the odd compatibility graph is
\(32P_4\sqcup24P_8\sqcup8C_{12}\sqcup2C_{16}\sqcup2C_{32}\), where subscripts count vertices. The path components allow unique perfect matchings and the cycle components give \(2^{12}\) choices. Two independent finite checks give \(\kappa(M)=3\), and the 32 switchable edges are paired by direction 9. Thus Theorem~\ref{thm:switch} excludes all \(2^{32}\) ten-dimensional square-switch matchings. Independent enumeration also recovers sixteen complete nine-dimensional paths with this fixed \(M\) (among 3,276,800 near-perfect candidates), and no complete cycle. This is not a classification of nine-dimensional codes with other even matchings.

For the eleven-dimensional result, copy the same \(M\) into the four layers of directions 10 and 11. In each direction-11 layer allow the 32 squares in directions 8 and 10 to switch independently. The proof for this \(2^{64}\)-member family is computer-assisted: the original compatibility components constrain the local states, and a locally forced closed component remains a proper component of the putative full code. The same-mode stage tests 65,536 reduced modes directly; the seven path exceptions and the three cycle exceptions are checked by closed components or certified connectivity cuts. In the last path representative the verifier checks 4,992 distinct endpoint pairs. For independent-layer modes, the separate certificate reconstructs 2,348 local two-layer states and 1,024 grouped graphs. Outside the final group only the neutral mode survives; the remaining states reduce to the same-mode exclusion or are disconnected. An independent cycle check proves the equality of the two switch patterns for any possible cycle. The full finite reduction, local support conditions and exceptional certificates are given in Chapters 3--4 of the technical supplement; the exact reconstruction commands appear below. These exclusions do not cover other even matchings, or paths having odd end directions.

The supplement also studies a narrower four-layer product that uses only the old path's edges and two auxiliary directions. It verifies the finite short-prefix obstruction for two nine-dimensional words and 55 coordinate insertions per word using an exact four-vertex frontier, with separate path and cycle targets. In this model old cube chords are forbidden. Chapters 6--8 of the supplement give the fiber constraints, limitations of turn counts, and the prefix-model scope; none is a global higher-dimensional nonexistence theorem.

\subsection{Odd-ended paths in a related ten-dimensional family}
The even perfect matchings from Theorem~\ref{thm:switch} can also be tested after deleting one even edge. For the specified seed there are exactly \(2^{41}\) distinct near-perfect matchings in this family: each original matching has \(512\) edges, and the two exposed vertices determine the deleted edge and hence the parent matching.

\begin{proposition}
None of these \(2^{41}\) matchings extends to a complete \(1\)-skew path with odd end directions.
\end{proposition}
\begin{proof}
An odd-ended full path has a perfect odd matching. In a one-switch block of the parent, the forced eight-cycle survives unless the deleted even edge belongs to that block; in a two-switch block there are two disjoint forced cycles and a single deletion cannot open both. An unswitched matching, even after deletion, cannot cross direction 10. Thus only a parent with one square switched can remain. If the deleted edge is horizontal, the layer without its endpoints carries an odd perfect matching which stays compatible after restoring the original direction-8 edge in that layer. The original union there has at least three components; restoring and then removing this one edge leaves an untouched closed component. If a vertical edge is deleted, only one vertical crossing survives. In each layer the exposed vertex of the removed crossing can use any odd direction, while the surviving crossing vertex can use only direction 9. The corresponding two ordered boundary vertices are the ends of one of the 32 eligible direction-8 edges. The exact finite replay over the 64 oriented pairs gives 32 with no perfect odd matching and, among the remaining pairs, minimum internal component count three for 24 and six for eight. The two layer choices are independent and the single crossing merges just one component from each layer. Hence the entire union still has at least five components. The annex checker branches on the odd neighbor of the unconstrained vertex, propagates forced degree-one edges, enumerates the two matchings of each remaining even cycle, and counts components by disjoint sets. This exhausts each local boundary case.
\end{proof}

\section{Supplementary finite constructions and structural constraints}\label{sec:finite}

For comparison, we also give the smaller-seed family and the independently certified low-dimensional extrema and interface constraints. The two density bounds below have different validity ranges; the iterated insertion is the stronger asymptotic result.
For context, the supercomposite restrictions in \cite{we} do not apply to every \(1\)-skew path. Here a port is an end direction. Let \(H_n\) be the largest size of a path with at least one boundary port (direction \(1\) or \(n\)), and \(B_n\) the largest size of a path with both ports equal to \(n\).
\subsection{Ten-dimensional witnesses and a smaller-seed family}

\begin{theorem}[Finite witnesses and the smaller-seed bounds] One has \(L_{10}\ge 996\) and \(C_{10}\ge 988\).
With \(c=3941/4096\), one also has \[
\begin{aligned}
L_n&\ge c2^n &&(n\ge 15),\\
C_n&\ge c2^n &&(n\ge 17, n\text{ odd}),\\
C_n&\ge c2^n+2n-136 &&(n\ge 18, n\text{ even}).
\end{aligned}
\] In particular \(C_n\ge  c2^n\) for \(n\ge 68\) and the lower limits
of both maximal coverage ratios are at least \(c\).
\end{theorem}

For dimension ten, let \(U\) be the supplied nine-dimensional 494-vertex
path word with direction 9 at both ends. The word
\(V=U^{\rm rev},8,7,6,7\) yields a 498-vertex path with end directions 9
and 7. Replaying \((U,V)\) from zero checks the turns and distinctness,
including the four added vertices. The cycle word
\(U,10,U^{\rm rev},10\) and the path word \(V^{\rm rev},10,V\) yield the
claimed counts. Their two old-coordinate copies occupy distinct layers,
and the representative seam is \(9,10,9\).

For the all-dimensional bounds, Appendix~\ref{app:basic} gives the induction,
including a repaired even-dimensional cycle. The four seeds are:

\begin{center}\begin{tabular}{@{}crc@{}}
\toprule
Seed dimension & Vertices & Density \\
\midrule

9 & 488 & \(61/64\) \\
11 & 1964 & \(491/512\) \\
13 & 7876 & \(1969/2048\) \\
15 & 31528 & \(3941/4096\) \\
\bottomrule
\end{tabular}\end{center}

The supplied direction words are finite inputs, not assumptions about
arbitrary dimensions. Selected independently replayable outputs of the
construction include:

\begin{center}\begin{tabular}{@{}crr@{}}
\toprule
Dimension & Path lower bound & Cycle lower bound \\
\midrule

10 & 996 & 988 \\
11 & 1964 & 1952 \\
13 & 7876 & 7856 \\
15 & 31528 & 31504 \\
16 & 63056 & 62904 \\
17 & 126112 & 126112 \\
18 & 252224 & 252124 \\
20 & 1008896 & 1008800 \\
\bottomrule
\end{tabular}\end{center}

These are lower bounds, not optimality claims. In particular the
construction does not imply that either maximum coverage ratio tends to
one.

\subsection{Exact small-dimensional values and boundary
forests}\label{exact-small-dimensional-values-and-boundary-forests}

\begin{theorem}[Seven-dimensional optima] \(L_7=118\) and \(C_7=104\).\end{theorem}

The following exact auxiliary values are computed by exhaustive search.

\begin{center}\begin{tabular}{@{}crrr@{}}
\toprule
\(m\) & \(H_m\) & \(B_m\) & \(C_m\) \\
\midrule

1 & 2 & 2 & 0 \\
2 & 4 & 4 & 4 \\
3 & 8 & 6 & 8 \\
4 & 16 & 16 & 12 \\
5 & 32 & 22 & 32 \\
6 & 58 & 52 & 44 \\
7 & 118 & 118 & 104 \\
\bottomrule
\end{tabular}\end{center}

Translate the start to zero. At each step append only the previous
direction plus or minus one, discarding out-of-range directions and
previously visited vertices. For the single-port search, use reversal
and coordinate reflection to start with the specified port. A cycle
using the largest direction can be rotated and translated to start with
that direction; at each prefix check the closing edge and its two
incident turns. A cycle not using that direction lies in a smaller cube.
For unrestricted paths in dimension seven, reflection reduces the first
direction to four possibilities. Their maxima are \(118,117,118,117\);
the visited-state counts are \(18738975,44406001,67475127,75275865\).
The independent C++ and Python enumerators provide cross-checks. The
104-vertex cyclic construction is already present in Wilson and Blaum's
recurrence \cite[Table II]{wb}; we report a recomputation and do not claim priority
for that construction.

Let \(f_m\) be the minimum number of components in a spanning path
forest of \(Q_m\) whose nontrivial paths are 1-skew and have port \(m\)
at both ends. Isolated vertices are allowed and count as components.

\begin{theorem}[Boundary forest optima] \((f_1,\ldots,f_8)=(1,1,2,1,2,4,4,3)\).\end{theorem}

The positive witnesses in dimensions six, seven and eight have
component-size lists \((16,16,16,16)\), \((4,4,60,60)\) and
\((32,104,120)\), respectively. The negative certificates use the exact
encoding in Subsection~\ref{certificates-and-reproducibility}. To cover isolated vertices, note that a
nontrivial same-port path has an odd number of edges, since its
directions alternate in parity. Thus a spanning forest has an even
number of isolated vertices. At most three components in dimension six
or seven with isolates would require two isolates and a path of at least
62 or 126 vertices, contradicting \(B_6=52\) or \(B_7=118\). In
dimension eight, at most two components with isolates cannot span the
cube; the smaller cases follow from the same parity observation and the
tabulated path bounds. Adding omitted vertices as isolates to any
partial forest shows that the maximum number of edges of a nonspanning
or spanning such forest is exactly \[
E_m=2^m-f_m.
\]

\subsection{Fiber and turn
inequalities}\label{fiber-and-turn-inequalities}

For a Hamilton 1-skew cycle in \(Q_n\), let \(c_i\) count edges of
direction \(i\). For \(n>m\), fixing the final \(n-m\) coordinates cuts
the cube into \(2^{n-m}\) fibers. Internal cycle edges form paths in
each fiber, since a cycle wholly in one fiber would be a separate
component. Every nontrivial fragment has port \(m\) at both ends. Thus
\[
\sum_{i\le m}c_i\le  E_m2^{n-m},\qquad
\sum_{i>m}c_i\ge  f_m2^{n-m}.
\] For instance any ten-dimensional Hamilton 1-skew cycle has
\(c_9+c_{10}\ge 12\) and, by reflection, \(c_1+c_2\ge 12\).

A cycle visiting more than one fiber, with \(D\) omitted vertices, still
has at least \(f_m2^{n-m}-D\) edges outside the first \(m\) directions.
For a complete path and \(m=6,7\), a fiber containing a global endpoint
has at most \(2^m-2\) internal edges: one single spanning fragment would
either have a boundary port, contrary to \(H_m<2^m\), or contain both
global endpoints, contrary to the path visiting other fibers. Each of at
most two exceptional fibers therefore adds at most two to the bound on
internal edges. The number of external edges is at least
\(4\cdot 2^{n-m}-5\), or \(4\cdot2^{n-m}-3\) if both endpoints are in
one fiber.

For a consecutive coordinate interval of size \(m\), write \(F=2^{n-m}\)
and let \(X\) count external edges of a cycle visiting multiple fibers.
Deleting those edges leaves \(X\) fragments, including isolates. A
fragment has at least one boundary port, so take \(h=H_m\), or \(h=B_m\)
for an end interval. If \(2^{m-1}\le  h\le  2^m\) and \(g=2^m-h\), a
fiber with \(k\) fragments contains at most both \(hk\) and
\(gk+2h-2^m\) vertices: use the separate bounds \(0,h,2^m\) for zero,
one and at least two fragments. Summing gives
\(S\le\min(hX,gX+(2h-2^m)F,2^n)\) for the cycle's size \(S\). For a path
use \(h=H_m\) and \(X+1\).

Let \(t_k\) count turns crossing between directions \(k\) and (k+1) in a
complete cycle. Because \(2c_i=t_{i-1}+t_i\) with \(t_0=t_n=0\), and
every \(c_i\) is even, every \(t_k\) is a multiple of four. Cut the
direction word into maximal runs on the two sides of \(k\). Each side
has \(t_k/2\) runs and their lengths in edges are at most \(B_k-1\) and
\(B_{n-k}-1\), respectively. Therefore \[
t_k\ge4\left\lceil\frac{2^{n-1}}{B_k+B_{n-k}-2}\right\rceil.
\] The central bounds for \(n=10,11,12,13,14\) are \(52,60,84,100,144\),
respectively (using either central cut for odd (n)). In dimension
\(2m\), the elementary bound \(B_m\le 2^m\) alone implies
\(t_m\ge 2^m+4\) for \(m\ge 2\). For complete paths put
\(a=k,b=n-k,Q=B_a+B_b-2\). If the end directions are on opposite sides
and \(t_k=2r-1\), use \(2^n-1\le (r-1)Q+H_a+H_b-2\). If both end
directions are on side \(a\) and \(t_k=2r\), use
\(2^n-1\le  rQ+2H_a-B_a-1\). These follow by applying the single-port
bound to the first and last runs.

\subsection{Two obstructed interfaces in dimension
ten}\label{two-obstructed-interfaces-in-dimension-ten}

In integer coordinates consider the triples of groups \[
\begin{aligned}
\mathcal G_1&=(\{0,1,2,3\},\{8,9,10,11\},\{28,29,30,31\}),\\
\mathcal G_2&=(\{0,1,2,3\},\{4,5,6,7\},\{12,13,14,15\}).
\end{aligned}
\] For either triple, the certified claim is that a spanning forest of
six nontrivial 1-skew paths in \(Q_9\), with end directions 9 and
endpoint set equal to the union of the three groups, can pair endpoints
only within the same group. No internal matching or edge is held fixed.
Subsection~\ref{certificates-and-reproducibility} describes the encoding and label constraint.

Consequently, a ten-dimensional cycle crossing between two layers at
exactly such a set cannot be Hamiltonian: crossing edges preserve the
endpoint label, so the three groups cannot lie on one cycle. Within
either layer there can be no isolated vertex in a Hamilton cycle, since
each vertex has only one edge in the crossing direction. The obstruction
persists under translation and the corresponding reflected coordinate
order. The crossings used by the supplied 988-vertex cycle at its lowest
direction yield the second interface after reflection and translation.
The result excludes completion preserving that interface, not completion
in general.

The no-isolates and dimensional restrictions are essential. A supplied
seven-dimensional forest for the second interface pairs
\((0,1),(2,3),(4,12),(5,13),(6,14),(7,15)\) and has component sizes
\(66,30,8,8,8,8\). Lifting it into a nine-dimensional layer, adding
directions 8 and 9 at each end, and filling the other vertices with
isolates gives a nine-dimensional counterexample to removing the
no-isolates condition. A broader nine-dimensional interface search was
inconclusive and is not part of the certificate.

\subsection{Matching structure and exact reduction for complete
cycles}\label{matching-structure-and-exact-reduction-for-complete-cycles}

A legal spanning degree-two subgraph is the union of its even-direction
and odd-direction perfect matchings. If one matching is fixed, any
alternating cycle in the symmetric difference of two compatible choices
of the other matching uses adjacent directions after compressing the
moving direction parity. Indeed the two choices adjacent to fixed
direction \(j\) can differ only by choosing \(j-1,j+1\). The other
coordinates remain fixed, so the compressed cycle is simple, and the
cyclic turn rule survives. Its length is a multiple of four: directions
alternate in parity and each coordinate is flipped an even number of
times.

Identify matchings with bijections between the two Hamming parity
classes. The components of their union are the cycles of the composite
permutation on one class. Replacing a matching on a \(2s\)-vertex
alternating cycle changes the sign of the permutation by
\((-1)^{s-1}=-1\), as \(s\) is even. Two Hamilton cycles sharing one
matching therefore differ on an even number of nonempty alternating
cycles. The same argument applies to complete paths sharing a perfect
matching and the same endpoints: close the near-perfect matching with
the same formal endpoint edge.

A legal square flip replaces two opposite edges of one matching on a
cube square by its other two edges, holding the other matching fixed.
The set of degree-two covers made solely of 4- and 8-cycles is invariant
under such flips. A cycle using minimum and maximum directions \((a,c)\)
has at least \(4(c-a)\) edges, by the turn divisibility above. An
8-cycle therefore uses exactly three consecutive directions and, up to
reversal and rotation, has word \((a,b,c,b,a,b,c,b)\). A legal square
flip must exchange directions \(j-1,j+1\) with fixed direction \(j\) at
all corners. If it meets an 8-cycle, it cannot exchange its middle
direction because the fixed directions at that edge's ends differ. It
thus acts on the exterior directions of that cycle's three-coordinate
cube and splits it into two 4-cycles. Otherwise the flip merges two
4-cycles into an 8-cycle. This rules out that reconfiguration method
from a square tiling, not longer alternating flips or arbitrary Hamilton
cycles.

For an exact reduction of a cycle in \(Q_n\), put \(m=n-1\), define \[
T(y)=\sum_{i=1}^{m} y_i(e_i+e_{i+1}),\qquad
s_q=\sum_{i=q}^m e_i,\quad s_n=0.
\] Here \(T\) is an isomorphism to the even-weight subspace, and the
\(s_q\) are in \(Q_m\). Choose a direction parity \(p\), and let
\(k_p(a)\) be the element of \({a,a+1}\) of parity \(p\), with
\(ell_p(a)\) the other element. If \(y_j\) is an ordinary Hamilton Gray
cycle in \(Q_m\) with flip directions \(a_j\), lift it by \[
x_{2j}=T(y_j),\qquad x_{2j+1}=T(y_j)+e_{k_p(a_j)}.
\] This is a Hamilton 1-skew cycle if and only if \(i\)
\(|ell_p(a_j)-k_p(a_{j+1})|=1\) cyclically, and (ii)
\(y_j+s_{k_p(a_j)}\) enumerates \(Q_m\) without repetition. Indeed
paired flips give \(e_{a_j}+e_{a_j+1}\), so the even-time vertices
enumerate the even-weight subspace. Translation by \(e_n\) identifies
the odd-time vertices using \(T(s_q)=e_q+e_n\). Every Hamilton 1-skew
cycle can be read this way starting at an even-weight vertex, because
its flip parities alternate. Small exact checks distinguish the two
requirements: the seam test alone admits eight candidates for lifting
\(Q_3\) to \(Q_4\), none complete; sixteen candidates lift \(Q_4\) to
full 1-skew cycles in \(Q_5\) under the enumeration convention in the
verifier.

\subsection{Endpoint fibers and the path reduction}
For a complete path suppose its first direction has parity \(p\). Its last direction has the same parity, and the edges of the opposite parity miss only the two endpoints. These edges preserve all parity-\(p\) coordinates. Each corresponding cube fiber has even cardinality, so the two unmatched vertices lie in the same fiber. Thus the endpoints coincide on every parity-\(p\) coordinate. Their Hamming distance is odd since the path has an odd number of edges. This result applies to every complete path, not just the fixed-matching family.

There is also an exact noncyclic counterpart of the preceding two-step reduction. Put \(m=n-1\), \(N=2^m\), and use the preceding \(T,s_q,k_p,\ell_p\). Given an ordinary complete Gray path \(y_0,\ldots,y_{N-1}\) in \(Q_m\) with flips \(a_j\), choose a parity \(p\) and a final direction \(d\) of that parity. Require \(|\ell_p(a_j)-k_p(a_{j+1})|=1\) for \(0\le j<N-2\) and \(|\ell_p(a_{N-2})-d|=1\). Require that the list of \(y_j+s_{k_p(a_j)}\) for \(0\le j<N-1\), followed by \(y_{N-1}+s_d\), be a permutation of \(Q_m\). These conditions are necessary and sufficient: the even-time vertices are \(T(y_j)\), each intervening odd-time vertex is \(T(y_j)+e_{k_p(a_j)}\), and the last is \(T(y_{N-1})+e_d\). Translation by \(e_n\) followed by \(T^{-1}\) turns the odd-time vertices into the displayed permutation. Conversely, normalize the first vertex of a complete path to zero and pair the first \(2N-2\) flips. Each pair is adjacent and gives a unique \(a_j\); the final flip gives \(d\). This recovers exactly the stated conditions. This is an equivalence, not a monotone existence rule in the dimension.

The detailed annex also proves parity balance of missing vertices within fibers, gives examples showing the limits of turn-count constraints, and derives the restricted four-layer product obstruction and the port-preserving bridge obstruction. Those results do not rule out other interfaces or classify dimensions.

\subsection{Certificates and
reproducibility}\label{certificates-and-reproducibility}

The finite path-forest formula chooses, at each vertex, either an
adjacent pair of incident directions or a single edge of direction
\(m\). Edge choices must agree at their endpoints. This specifies
internal vertices and endpoints, with no isolates. Prescribe the
endpoint count separately on the two Hamming parity classes; a
paired-port path has one endpoint of each parity. The direction parity
of \(m\) gives a perfect matching, and the other parity gives a matching
missing the endpoints. Orient each component from its even-weight
endpoint. A binary rank on even-weight vertices starts at zero at an
endpoint and increases at each directed two-step transition, with
arithmetic overflow forbidden. This excludes cycles. Conversely the
two-step positions along every path supply valid ranks, since there are
at most \(2^{m-1}\) even vertices. XOR translation permits the
normalization of one even endpoint to zero where used. For interface
exclusions, propagate the group label of each even endpoint along this
orientation and require a different group at some odd endpoint. This
expresses precisely the forbidden cross-group pairing.

The evidence archive supplies the formula generator, compressed LRAT
proofs, proof checker, enumeration code, explicit words and independent
replay tools. The seed verifier is separate from the search. The absence
of a search result is not used in any of the exclusions. See the
annex reproduction guide for the commands and the distinction
between the compact construction package and the certified finite
evidence.

\section{Reproducibility and remaining questions}\label{sec:replay}
The self-contained annex contains data, verifier sources, checksums, and complete replay commands. In particular, \texttt{verify9/verify.py} verifies the printed certificate independently of all higher-dimensional calculations; no external search program is needed for Theorem~\ref{thm:counterexample}. The density seed and connector are listed with the replay commands in the annex. Independent replay verifies \((m,\ell_0,s)=(17,7,126264)\), \((\delta,t,z)=(76,27,1044)\), and the connector residue property. Examples of the certified lower bounds are paths of sizes \(126264,252528,505088,1010176\) in dimensions 17--20, and cycles of sizes \(505056,1010080\) in dimensions 19 and 20. The finite matching checks, earlier LRAT witnesses, and more detailed structural derivations are catalogued in the annex. Search logs with unknown outcome are not evidence for any theorem.

The nine-dimensional counterexample is unconditional and does not rely on the high-dimensional results. This paper does not decide the existence of a complete path or cycle in dimension ten, the other higher-dimensional complete-cycle questions, or whether either optimal coverage converges to one.

\section*{AI assistance}
ChatGPT 6.2 Astra assisted in finding the counterexample, developing the mathematical derivations, and polishing the language of the manuscript.

\appendix
\section{Four-fiber induction without insertions}\label{app:basic}

We use integer cube labels with direction \(d\) toggling bit \(d-1\).
Translations are XOR translations. Arithmetic on vertex lists below is
understood entrywise; the displayed coordinate blocks occupy disjoint
bits.

\subsection{Seed conditions}\label{a.1.-seed-conditions}

Let \(R=L+2\), \(m=L+R+1\), \(L\ge1\). A seed \(A=(a_0,\ldots,a_{s-1})\)
in \(Q_m\) starts at zero, has end directions \(m,1\), and starts with
the \(R+1\) directions \(m,m-1,\ldots,L+1\). Put \[
h=\sum_{i=L+1}^{m-1}2^i,\qquad
f_j=h+\sum_{i=L-j}^{L-1}2^i\quad(1\le j\le L),\qquad
F=\{f_1,\ldots,f_L\}.
\] Require \(V(A)\cap F=\varnothing\). The prefix gives
\(a_r=\sum_{i=m-r}^{m-1}2^i\) for \(0\le r\le R+1\), in particular
\(a_R=h\) and \(a_{R+1}=h+2^L\).

\subsection{One lift}\label{a.2.-one-lift}

Insert a low bit and a high bit. Each old vertex \(x\) now has four
copies \(2x+u+bv\) with \(u,v\in\{0,1\}\) and \(b=2^{m+1}\). If
\(A_*=(a_1,\ldots,a_{s-1})\), the cyclic list \[
B=(0,\ 2A+b,\ 2\operatorname{rev}(A)+1+b,\ 2A+1,\ 2\operatorname{rev}(A_*))
\] uses four disjoint fibers with \(s\) vertices each. Interior
directions are the old ones plus one. The two low-bit seams have triple
\((2,1,2)\), and the interior high-bit seam has triple
\((m+1,m+2,m+1)\). The final vertex is \(2a_1=2^m\), so the closing
direction is \(m+1\); its adjacent directions are \(m\) and \(m+2\). The
list therefore gives a legal cycle of size \(4s\).

To obtain a path \(A^+\), remove the final \(R-1\) vertices of the
linear list \(B\) (the vertices \(2a_{R-1},\ldots,2a_1\)). The retained
endpoint is \(2h\), entered in direction \(L+2\). Append
\(2f_1,\ldots,2f_L,2f_L+1\). These points have unused old projections in
\(F\), and their incoming directions are \(L+1,L,\ldots,2,1\). Thus the
path is simple and legal with \(4s-(R-1)+(L+1)=4s\) vertices. The
initial high flip followed by the first copy retains the new descending
prefix \(m+2,m+1,\ldots,L+2\). The new parameters are \(m+2,L+1,R+1\).
The new forbidden points are \(b+2f_j\) for \(1\le j\le L\), and
\(b+2f_L+1\); their high bit is one and their old projections were
forbidden. The appended tail has high bit zero. Consequently the
forbidden condition persists.

\subsection{Projection and the selected
copy}\label{a.3.-projection-and-the-selected-copy}

Let \(A_k\) be the path after \(k\) lifts from \(A_0=A\). It has size
\(s4^k\) in dimension \(m+2k\), and end directions \(m+2k,1\). The
original projection is \[
\pi_k(v)=\lfloor v/2^k\rfloor\bmod 2^m.
\] Every new forbidden point projects at one step to an old forbidden
point. Every inserted tail point likewise projects at one step to an old
forbidden point. Induction therefore gives
\(\pi_k(V(A_k))\subseteq V(A_0)\cup F\). Thus any unused original point
outside \(F\) is permanently unoccupied in all fibers.

For \(k\ge1\) put \[
h_k=\sum_{i=m+k}^{m+2k-2}2^i,\quad
\mathcal R_k=\{u+2^kx+h_k: 0\le u<2^k,\ u\equiv1\bmod2,\ 0\le x<2^m\}.
\] An empty sum is zero. This region selects the outer low bit one, the
outer high bit zero, and all inner high bits one. It intersects the
outer third full copy and just the final point of the outer appended
tail. In the outer third copy, each inner high bit one selects a full
first or second copy at that level, not the trimmed fourth copy or its
tail. Hence the occupied set in the region is precisely \[
\{u+2^ka+h_k: 0\le u<2^k,\ u\equiv1\bmod2,\ a\in V(A_0)\}
\ \cup\ \{e_k\},\qquad e_k=(2^k-1)+2^kf_L+h_k.
\] The formula for the endpoint follows by iterating the new
forbidden-point formula and then taking the final low-bit append. In
particular the only occupied point in the region with original
projection \(f_L\) is \(e_k\). For \(u=1\), every inner low bit is zero;
this selects the first, forward copy at every inner layer. Therefore
\(\phi_k(x)=1+2^k x+h_k\) embeds one contiguous forward copy of the
entire seed. Its zero-based first index is \(2s4^{k-1}+k\): the outer
third copy begins at \(2s4^{k-1}+1\), and the first copy starts one
position in at each of the remaining \(k-1\) levels.

\subsection{Repair at one copy and closing the
cycle}\label{a.4.-repair-at-one-copy-and-closing-the-cycle}

Take a finite repaired path \(P_0\) with \(V(P_0)\subseteq V(A_0)\), the
same endpoint vertices and directions, and \(|P_0|=s-\delta\). Also take
a simple 1-skew connector \(T\) of \(t\) edges starting at \(f_L\), with
end directions \(1,m\), disjoint from \(V(P_0)\), and ending at some
\(z\notin V(A_0)\cup F\). On each unmodified \(A_k\) replace just the
selected copy \(\phi_k(A_0)\) by \(\phi_k(P_0)\). Call the result
\(P_k\). This preserves both local seams and all global endpoints, and
removes exactly \(\delta\) vertices.

From \(e_k\), append three direction lists, where \(W(T)\) is the
direction word: \[
(2,\ldots,k),\qquad (d+k:d\in W(T)),\qquad (m+k+1,\ldots,m+2k).
\] The first list sets the inner low bits to zero, stays in
\(\mathcal R_k\) over \(f_L\), and meets the old path only at \(e_k\).
It ends at \(\phi_k(f_L)\), also when the list is empty for \(k=1\). The
second runs along \(\phi_k(T)\), avoids the retained subpath in this
copy, and cannot meet another copy with different low bits. The old
global endpoint has different low bits when \(k>1\), and when \(k=1\) it
is the starting point and is not revisited. The third list stays over
the permanently vacant point \(z\) and flips distinct upper bits. The
first and third lists project to \(f_L\) and \(z\), respectively; the
simple connector meets these projections only at its endpoints. Thus no
new repeated vertex occurs. At the new joins the directions progress
from \(1\) to \(2\) (if the first list is nonempty), from \(k\) to
\(k+1\), and from \(m+k\) to \(m+k+1\); if \(k=1\) the first two joins
are replaced by \(1,2\). The first and final directions of the extended
path both equal \(m+2k\).

The extended path has \(s4^k-\delta+t+2k-1\) vertices. Join it to its
reversed copy in a new high layer, closing with two new high-direction
edges. Each seam is \((m+2k,m+2k+1,m+2k)\), and the layers are disjoint.
In dimension \(n=m+2k+1\) this gives \[
2(s4^k-\delta+t+2k-1)=\frac{s}{2^m}2^n+2n+2t-2m-4-2\delta .
\] The unmodified construction gives the paths of size \(s4^k\) for all
\(k\ge0\) and the corresponding odd-dimensional cycles for \(k\ge1\).
Doubling the unmodified path with a single seam at its highest-direction
end gives the even-dimensional paths of the same density.

The specified finite seed of dimension fifteen has \(s=31528\), \(L=6\),
\(R=8\), \(\delta=76\) and \(t=25\). Its repair deletes precisely the
zero-based ranges \([3593,3624]\) and \([3788,3831]\) inclusive, with
replacement seam triples \((6,5,6)\) and \((7,6,7)\). The direction
word, deletion indices and connector word are in the compact
construction evidence. Substitution gives the smaller-seed bounds in Section~\ref{sec:finite}.


\begin{thebibliography}{9}

\bibitem{hir} G. S. Himelfarb and M. Schwartz, Improved Constructions of Skew-Tolerant Gray Codes, \emph{IEEE Trans. Inf. Theory} 71 (2025), 8017--8028. \href{https://doi.org/10.1109/TIT.2025.3592490}{DOI}.
\bibitem{venn} S. Brenner, P. Gregor, T. M\"utze and F. Verciani, On Minimum Venn Diagrams, \emph{SoCG 2026}, LIPIcs 367, Article 21. \href{https://doi.org/10.4230/LIPIcs.SoCG.2026.21}{DOI}.
\bibitem{slater} P. J. Slater, Research problems 109 and 110, \emph{Discrete Math.} 76 (1989), 293--294. \href{https://doi.org/10.1016/0012-365X(89)90330-0}{DOI}.

\bibitem{slater79} P. J. Slater, A problem concerning restricted Gray codes, open problem session, in \emph{Proceedings of the Tenth Southeastern Conference on Combinatorics, Graph Theory and Computing}, 1979, pp.~918--919. Bibliographic details as recorded in \cite{venn}.
\bibitem{br} B. Bultena and F. Ruskey, Transition restricted Gray codes, \emph{Electron. J. Combin.} 3(1) (1996), R11. \href{https://doi.org/10.37236/1235}{DOI}.
\bibitem{survey} T. M\"utze, Combinatorial Gray codes---an updated survey, \emph{Electron. J. Combin.}, Dynamic Survey DS26 (2023). \href{https://doi.org/10.37236/11023}{DOI}.
\bibitem{we} E. L. Wilmer and M. D. Ernst, Graphs induced by Gray codes, \emph{Discrete Math.} 257 (2002), 585--598. \href{https://homes.cs.washington.edu/~mernst/pubs/graycodes-dm2002.pdf}{Author copy}.
\bibitem{wb} J. A. Wilson and M. Blaum, Skew-tolerant Gray codes, U.S. Patent 7,019,673 B2 (2006), Table II. \href{https://patents.google.com/patent/US7019673B2/en}{Patent}.
\end{thebibliography}
\end{document}